\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Recovery threshold orders for OverICA},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 90C22, 60B20, 62H25, 52A20; arXiv: cs.LG, math.ST, math.OC, math.PR},
  pdfkeywords={independent component analysis, semidefinite programming, random matrices}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{advantage}{4/125}{%
  \textbf{[MISSING VAL: #1]}}%
}

\title[Recovery threshold orders for OverICA]{Recovery threshold orders for OverICA}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}

\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $11$ of $11$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/arxiv-1901-08334-overcomplete-independent-compon-synthesis}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We determine when the population OverICA semidefinite program recovers an atom from the exact span of $k$ independent uniform directions in dimension $p\ge2$. For an independent matrix with independent standard Gaussian entries set $a=1$. For the outer product of an independent uniform unit vector set $a=2$. The highest scoring atom is uniquely optimal with probability tending uniformly to one for $1\le k\le 10^{-5}p(\log p)^a$. For $p\ge 2^{64}$ and $2^{44}p(\log p)^a\le k\le p(p+1)/2$, a positive definite feasible point beats every atom with probability at least $1-1/p$. Thus the two threshold orders differ by a logarithm and both refute the quadratic prediction of Podosinnikova and coauthors. The critical constants remain undetermined. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1901-08334-overcomplete-independent-compon-synthesis}.
\end{abstract}

\maketitle

\section{Which direction wins?}
The best generator wins among convex combinations. A signed combination may stay positive definite and beat every generator. We determine the scale of this effect for the population program of Podosinnikova and coauthors~\cite{ica}.

Take independent uniform $d_i$ on the unit sphere in $\mathbb R^p$, $p\ge 2$, with $1\le k\le p(p+1)/2$ directions. Write
\[
 A_i=d_i d_i^\top,\quad W=\operatorname{span}\{A_i\},\quad
 K=\{B\in W:B\succeq0,\ \operatorname{tr}B=1\}.
\]
Program (13) of~\cite{ica} maximizes the Frobenius inner product $\langle G,B\rangle$ on $K$. Independently draw $G$ with independent standard normal entries ($a=1$), or take $G=uu^\top$ for an independent uniform unit vector $u$ ($a=2$). Write $s_i=d_i^\top Gd_i$, $s_*=\max_i s_i$. Let $R_a$ be the probability that some atom is optimal, allowing ties. Let $U_a$ require both a unique highest scoring index and a unique optimizer equal to its atom. Put
\[
 L=\log p,\qquad c=10^{-5},\qquad C=2^{44},\qquad
 J_a=\{k\in\mathbb N:p<k\le cpL^a\}.
\]
All logarithms are natural and limits concern growing dimension. We use two constructions. First, we tilt a sample covariance toward high scores while preserving positive definiteness. Second, we interpolate all score gaps in a matrix whose kernel is the winning line. The first construction certifies failure and the second proves uniqueness.

\begin{theorem}\label{thm:recover}
For each law $J_a$ is eventually nonempty and $\inf_{k\in J_a} U_a(p,k)\to1$. In particular the limit holds along every sequence eventually in this range.
\end{theorem}
\begin{theorem}\label{thm:fail}
If $p\ge 2^{64}$ and $CpL^a\le k\le p(p+1)/2$, then with probability at least $1-1/p$ some positive definite member of $K$ scores strictly above $s_*$. Thus $R_a(p,k)\le1/p$.
\end{theorem}

\subsection{Prior work}
For each fixed $\varepsilon>0$, Theorem 2.1 of~\cite{ica} proves unique recovery for the rank-one law when $k<(2-\varepsilon)pL$, with probability tending to one as $p\to\infty$. We retain its exact span assumption. The conjecture in the abstract uses $k<p^2/4$ and Section 2.4.1 uses $k\le p^2/4$. We address both formulations. The rank-one span criterion of Wang and Seigal~\cite{ident} concerns identifiability. It does not exclude a full-rank competitor. Xiao and coauthors~\cite{xiao} bound samples for planar rotation estimation with equally spaced directions. Our span is given. For Gaussian ellipsoid fitting, Potechin and coauthors~\cite{ptvw} give feasibility up to a polylogarithmic loss from quadratic size. Hsieh and coauthors~\cite{hkpx} and Tulsiani and Wu~\cite{tw} each reach a small constant multiple. Theorem 1.2 of Misiakiewicz and Wen~\cite{fit} locates the Gaussian ellipsoid feasibility transition at a quarter of squared dimension. That problem prescribes equal quadratic values. Here the gaps to the winning score prescribe unequal values and force a null direction.

\begin{corollary}\label{cor:quadratic}
For either law and fixed $0<\alpha<1/2$, recovery at $k=\lfloor\alpha p^2\rfloor$ has probability at most $1/p$ eventually. For $p=2^m$, $m\ge64$, failure at $k=p^2/8$ has probability at least $1-2^{-m}$. Neither quadratic prediction holds along all admissible sequences.
\end{corollary}
\begin{proof}
The failure range eventually contains each indicated fixed fraction. For the explicit case $2^{44}m^2\le 2^{m-3}$ at the initial exponent and the left side grows by a factor less than two at each step. Use $L<m$. The sequence with $\alpha=1/8$ meets both predictions' hypotheses.
\end{proof}
\begin{corollary}\label{cor:order}
The two bounds give orders $pL$ and $pL^2$, respectively. For $0<\varepsilon<2$ the ratio of the rank-one success endpoint to the earlier endpoint is $L/(10^5(2-\varepsilon))$. It exceeds one exactly when $L>10^5(2-\varepsilon)$, whose right side tends to $2\cdot10^5$ as $\varepsilon$ decreases to zero.
\end{corollary}
\begin{proof}
Divide the endpoints. The bounds hold uniformly on opposite sides with fixed constants, without any assertion of a sharp constant.
\end{proof}
\begin{corollary}\label{cor:separate}
When $L\ge C/c+1$ the interval $[CpL,cpL^2]$ contains an integer. For every sequence choosing such integers whenever this condition holds, $R_1\le1/p$ there and $U_2\to1$.
\end{corollary}
\begin{proof}
The width is at least $cpL>1$. Also $p\ge2^{64}$ and $cL^2<p/2$ by the exponential series. Apply the two bounds.
\end{proof}

\section{Geometry and a finite obstruction}
\begin{lemma}\label{lem:program}
For any nonempty list of unit directions and any real $G$, each atom is feasible and its objective value is $s_i$. Symmetrizing $G$ preserves every feasible score and the optimum. The maximum is attained and is at least $s_*$, with equality exactly when an atom is optimal.
\end{lemma}
\begin{proof}
The atom has trace one and is positive semidefinite. The skew part pairs to zero with symmetric matrices. The feasible set is closed with nonnegative eigenvalues summing to one, hence compact. Compare the maximum with the best atom.
\end{proof}
\begin{lemma}\label{lem:ind}
The atoms are almost surely linearly independent throughout the stated dimension range.
\end{lemma}
\begin{proof}
Before normalizing independent Gaussian vectors the Gram determinant of their outer products is a polynomial. Coordinate vectors followed by their pairwise sums give independent products by inspection of off-diagonal entries. The polynomial is nonzero even for any initial segment of that list. Normalization preserves independence.
\end{proof}
\begin{proposition}\label{prop:simplex}
For $k\le p$ the atoms are almost surely affinely independent and $K$ is their convex hull. Both laws give $U_a=1$.
\end{proposition}
\begin{proof}
The directions themselves have full column rank almost surely. Testing a feasible expansion against dual basis vectors makes each coefficient nonnegative. Trace fixes their sum. Ties have probability zero by continuity of Gaussian linear forms or the null sets of distinct quadratic forms on the sphere.
\end{proof}
\begin{proposition}\label{prop:edge}
For each $p\ge2$ both laws have $R_a(p,p+1)<1$.
\end{proposition}
\begin{proof}
Take coordinate directions and $j/\sqrt p$ for the all-ones vector $j$. Let $u$ be a sign vector divided by $\sqrt p$, with sign sum of absolute value at most one. At $G=uu^\top$ the best atom scores $1/p$. The feasible matrix
\[
 B=((p+1)I-jj^\top)/p^2
\]
has trace one, smallest eigenvalue $1/p^2$ and score at least $(p+1-1/p)/p^2>1/p$. Keep its coefficients $(p+1)/p^2$ and $-1/p$ fixed as the directions vary. Trace stays one and both strict inequalities persist on open sets of positive probability for either law.
\end{proof}
\begin{proposition}\label{prop:example}
For $p=5$, $k=6<25/4$, take the preceding unit directions and signs $(-1,-1,-1,1,1)$. Their outer products are independent. The positive definite feasible matrix above scores $29/125$ against $s_*=1/5$, so no atom wins.
\end{proposition}
\begin{proof}
Only the last atom has off-diagonal entries. Substitute $(j^\top u)^2=1/5$ in the formula for $B$. The rational calculation gives a surplus of $\val{advantage}$.
\end{proof}

\section{Constructing a better feasible point}
We prove Theorem~\ref{thm:fail} first. Write $d_i=x_i/\|x_i\|$ using independent standard Gaussian vectors. Let $b=\operatorname{tr}G/p$, $S=(G+G^\top)/2$, $F=\|S-bI\|_F$ and $H=(S-bI)/F$ when $F>0$. Set
\[
 t=2^{-14}\sqrt{k/p},\quad q_i=x_i^\top Hx_i,\quad
 h_i=\max(-8,\min(8,q_i)),\quad
 M=k^{-1}\sum_i[1+t(h_i-\bar h)]x_ix_i^\top .
\]
Bars denote empirical means. We show that $B=M/\operatorname{tr}M$ works. The gain grows as $\sqrt{k/p}$ because clipping keeps the random matrix fluctuation bounded even when the weights change sign.

\paragraph{Mean and fluctuations.}
Condition on $H$ and suppose $t\ge1$, $t\le\sqrt p/16384$ and $-t\lambda_{\min}(H)\le1/16$. A single draw has $\mathbb E q=0$, $\mathbb E q^2=2$ and $\mathbb E q^4=12+48\operatorname{tr}H^4\le60$ by expansion in an eigenbasis. Thus $\mathbb E(qh)\ge 2-60/64=17/16$ and $\mathbb E[(qh)^2]\le128$. Replace $\bar h$ by $\mathbb Eh$ to obtain $M_0$. In that basis its mean is diagonal. The covariance of $x_j^2$ with $h$ has the sign of the eigenvalue $\lambda_j$ or vanishes, and has magnitude at most $2|\lambda_j|$. Indeed, symmetrize in an independent copy of $x_j^2$ and use monotonicity and the unit Lipschitz bound. Hence
\[
 \mathbb EM_0\succeq(1-2/16)I,\qquad
 \operatorname{tr}\mathbb EM_0\le p+2t\sqrt p .
\]
Let $v$ be a unit vector and let $g$ be a measurable function with $|g|\le D$. Both are fixed given $H$, and the draws $x_i$ remain independent. The average of $g(x_i)(v^\top x_i)^2$ over $i$, centered at its mean, has two-sided tail at most $2\exp(-k r^2/(128D^2))$ at $0<r\le D$. Indeed the centered absolute moments of order $l\ge2$ are at most $l!(4D)^l$ by Gaussian moments. Sum the exponential series at $r/(64D^2)$. The same bound holds for the average of $g(x_i)$ alone. The weight of each draw in $M_0$, in the unweighted covariance and in $t\bar h$ is such a function of that draw. Use $(D,r)=(17t,1/8),(1,1/8),(8t,1/16)$, respectively. A quarter-net of size at most $9^p$ doubles the first two errors. Outside probability $6e^{-25p}$ the resulting norm errors are at most a quarter each and the scalar error at most $1/16$. Thus $\|M-\mathbb EM_0\|\le3/8$, giving $M\succeq I/2$ and trace below $2p$.

Chebyshev gives $\overline{qh}\ge1$ and $|\bar q|\le1/64$ except with probability $40960/k$ at most. Then $\langle H,M\rangle=t\overline{qh}+(1-t\bar h)\bar q\ge3t/4$. Normalization gives a feasible score at least $b+3Ft/(8p)$.

\paragraph{Comparison with all atoms.}
Here $256L^{a/2}\le t\le\sqrt p/16384$. In the rank-one case $b=1/p$, $F\ge1/2$ and $-\lambda_{\min}(H)\le2/p$. The lower score exceeds $32L/p$, which bounds $s_*$ whenever all squared radii exceed $p/2$ and $|u^\top x_i|\le4\sqrt L$. For Gaussian entries, $\|S\|\le8\sqrt p$, $|b|\le1$ and $F\ge p/3$ imply $-\lambda_{\min}(H)\le27/\sqrt p$. The lower score exceeds $4\sqrt L$. Each atom score conditional on the directions is standard normal. For the matrix norm use the same net with scalar threshold $4\sqrt p$. The squared norm $F^2$ is chi-squared with $p(p+1)/2-1$ degrees of freedom by orthogonal projection. Normal tails and the chi-squared lower half tail $e^{-\nu/16}$ in dimension $\nu$ give total exceptional probability at most
\[
 40960/k+2p^{-6}+(p^2+11)e^{-p/16}<1/p .
\]
For the last term use $e^x\ge x^4/24$. This proves the failure bound.

\section{Matching the scores}
Write $\Pi_W$ for orthogonal projection in Frobenius norm. A score match is a symmetric $T$ satisfying $d_i^\top Td_i=s_i$ for every $i$.
\begin{lemma}\label{lem:min}
For any symmetric objective the unique match of minimum Frobenius norm is its projection onto $W$.
\end{lemma}
\begin{proof}
All matches differ from the projection by symmetric elements of $W^\perp$. Apply Pythagoras.
\end{proof}
\begin{theorem}\label{thm:dual}
Along any sequence eventually in $J_a$, with probability tending to one there exists a score match $T=\Pi_W(S)+Y$ with $Y$ symmetric in $W^\perp$, largest eigenvalue $s_*$ and corresponding eigenspace the winning line. In the Gaussian case one may choose a measurable function of directions and objective which works with probability tending to one.
\end{theorem}
Indeed such a match implies Theorem~\ref{thm:recover}. Every feasible $B$ has $\langle G,B\rangle=\langle T,B\rangle\le s_*$. Equality requires its range to lie in the winning line. Scores are almost surely distinct. The sequence assertion implies uniformity by choosing a worst integer each time, since eventually $p+1\in J_a$.

\begin{proposition}\label{prop:gap}
Along sequences eventually in $J_1$, with $\sigma^2$ the variance of $d^\top Gd$ over a fresh uniform direction given $G$, we have $(s_*-b)^2/(2\sigma^2\log k)\to1$ in probability.
\end{proposition}
\begin{proof}
The sphere fourth moment gives $\sigma^2=2F^2/(p(p+2))\to1$ in probability and $b\to0$. Conditional on the directions the Gaussian scores have correlations $(d_i^\top d_j)^2$ bounded simultaneously off diagonal by $10L/p$ with high probability by spherical tails. At $z=(1-\varepsilon)\sqrt{2\log k}$ for fixed $0<\varepsilon<1$ the expected exceedance count diverges. For correlation $r$ the joint upper tail differs from the independent product by the integral from zero to $r$ of the bivariate normal density at $(z,z)$, by differentiating the density and integrating twice. Relative to the product this is $O(r(1+z)^2 e^{rz^2})=o(1)$ by the normal tail bound. The second moment gives an exceedance. A union bound at factor $1+\varepsilon$ gives the other side.
\end{proof}

\subsection{Proof of the score match theorem}
Work with standardized scores $w_i=(s_i-b)/\sigma$ in the Gaussian case and $w_i=s_i$ otherwise. Write $w_*$ for the maximum and $i_*$ for its index. In the first case select directions with $w_i\ge\sqrt L/120$. In the second select those with $pw_i\ge L/100$. The maxima satisfy $w_*\sim\sqrt{2\log k}$ and $pw_*\sim2\log k$, respectively, in probability. For rank one this follows by taking the maximum of independent squared Gaussian coordinates and using uniform concentration of all radii.

Given the objective, selection factors across directions. Revealing the selected vectors fixes the winner whenever the set is nonempty and leaves independent draws below the cutoff.

The selected set has size $m=O(p^{1-\delta})$ with high probability for some fixed $\delta>0$. Indeed rank-one tails follow from Gaussian normalization. For Gaussian scoring condition on a typical $G$ with standardized traceless matrix of norm $O(\sqrt p)$ and squared Frobenius norm $p(p+2)/2$. The centered Gaussian quadratic form divided by $p$ has log moment generating function $O(t^2)$ for $|t|=O(\sqrt L)$ by expansion of the determinant. Restricting the radius to exceed $\sqrt{p/2}$ gives a polynomially small upper and lower tail at the cutoff. Apply Markov to the selected count. In an eigenbasis the selection depends only on absolute coordinates. Conditional signs remain independent. All squared coordinates are $O(L/p)$ with high probability. For any fixed unit combination of selected columns the squared norm is a sum of independent squared sign sums with variance proxies totaling one and maximum $O(L/p)$. The exponential moment bound for signs and Bernstein's inequality give deviation probability $\exp(-\Omega(p/L))$ for fixed positive error. A quarter-net in dimension $m$ therefore places the selected Gram spectrum in $[3/4,5/4]$.

Let $V$ be their span, $b_i$ their dual basis in $V$, and $Q$ an orthonormal frame for $V^\perp$ of dimension $q=p-m$. Put
\[
 D=\sum_{i\ {\rm selected}}(1-w_i/w_*)b_i b_i^\top .
\]
This is positive on $V$ off the winning line and $\|D\|\le4/3$. Seek normalized slack $D+QRQ^\top$ with $R$ positive definite. Conditional on the selected indices and their vectors and the objective, the $n=k-m$ remaining vectors are independent with the original law restricted below the cutoff. For these put
\[
 y_j=Q^\top d_j,\quad P_j=y_jy_j^\top/\|y_j\|^2,\qquad
 r_j=(1-w_j/w_*-d_j^\top Dd_j)/\|y_j\|^2 .
\]
We need $\langle P_j,R\rangle=r_j$. For Gaussian scores start with $R_0=I$. For rank one let $v=Q^\top u/\|Q^\top u\|$ and set
\[
 A=\|Q^\top u\|^2/w_*,\quad
 \alpha=2nA/(q(q+2)),\qquad R_0=I+\alpha vv^\top .
\]
With $K'_{ij}=\langle P_i,P_j\rangle$, $f_j=r_j-\langle P_j,R_0\rangle$, and $\xi_j=f_j-\bar f$, exact interpolation is
\[
 R=R_0+\bar f I+\sum_j[(K')^{-1}\xi]_jP_j .
\]

\paragraph{Controlling inversion.}
Write $K'=M'+E$ where $M'=(1-1/q)I+\mathbf1\mathbf1^\top/q$. With high probability $\|E\|=O(p^{-1/8})$, maximum row Euclidean norm is $O(\sqrt n/q)$ and $\|\sum P_j\|=O(n/q)$. The density relative to uniform is at most two. For $P-I/q$ the conditional mean has Frobenius norm $O(\sqrt{\pi}/q)$ with $\pi$ the deleted probability, by Cauchy--Schwarz in each traceless unit test direction. Its covariance norm is $O(q^{-2})$ by the spherical fourth moment. Center the matrices and form their off-diagonal Gram matrix. In the trace of its fourth power cycles on four distinct indices contribute $O(n^4/q^6)$ by the trace of the fourth covariance power. Those on three or two contribute $O((n^3+n^2)/q^4)$ by conditioning at the repeated vertex and using eighth spherical moments. Restoring the mean costs $O_{\Pr}(n/q^2)$ in norm by the covariance bound. Markov gives the asserted norm. The row estimate follows by conditioning on one direction and truncating squared inner products at $10L/q$ before applying Hoeffding to their squares. A quarter-net and the spherical exponential moment give the last bound since $n\ge q$.

Up to a constant and a uniformly polynomially small error, $f_j$ equals
\[
 h_j=-w_j/w_* \quad\hbox{or}\quad
 h_j=-(A+\alpha)(v^\top P_jv-1/q),
\]
respectively. Indeed the squared projections onto $V$ are uniformly $O((m+L)/p)$ by Gaussian tails. In the second case $\|\Pi_V u\|^2=O(mL/p)$ by the selected Gram bound, so the mixed terms after division by $w_*$ are polynomially small by the scalar spherical tail for $(\Pi_Vu)^\top d_j$. The constant is zero or $-(A+\alpha)/q=o(1)$. Indeed, for $e_j=\|\Pi_Vd_j\|^2$, $a_j=(\Pi_Vu)^\top d_j$ the respective errors multiplied by $1-e_j$ are
\[
 e_j(1-w_j/w_*)-d_j^\top Dd_j,\qquad
 e_j-d_j^\top Dd_j-(a_j^2+2a_j u^\top Qy_j)/w_* .
\]
The sample mean of $h$ is polynomially small by the deleted probability, bounded fourth moments and Chebyshev.

Write $\rho=q/(q-1)$. Then
\[
 \left\|\sum_j\big[((K')^{-1}\xi)_j-\rho\xi_j\big]P_j\right\|=o(1)
\]
in probability. To see this, $E\xi$ has polynomially small maximum entry. Conditional on a row direction $z$, its leading terms are independent copies of $(z^\top Pz-1/q)h$. Their mean is polynomially small times $1/q$. Under uniform sampling use the fourth spherical moment, giving $O(\sqrt p/(p^2 w_*))$ for Gaussian scores by the standardized operator norm and $O((A+\alpha)L/q^3)$ for rank one since $|z^\top v|^2=O(L/p)$ on sampled rows. Conditioning costs $O(\sqrt{\pi}/q)$ by Hölder. Truncating inner products at the preceding squared cutoff and $|h|$ at a sufficiently large constant costs polynomially little by the same argument. Hoeffding and a union bound now give deviations $O(\sqrt{nL}L/q)$. The remaining uniform errors cost at most $O(n/q)$ times their size. Since $(M')^{-1}$ has bounded absolute row sums and sends $\xi$ to $\rho\xi$, a second resolvent expansion bounds the remainder in maximum norm by $O((\sqrt n/q)\|E\|\sqrt n)$. Multiplying by $\|\sum P_j\|$ proves the claim.

\paragraph{Why a spike is needed.}
For Gaussian scores replace $w_j$ from below by $-\sqrt L/120$ when smaller, giving a lower bound on the slack. For rank one clip $h$ at magnitude $\theta=1/96$ for concentration only. This changes no sample with high probability since $p w_j<L/100$, $pw_*\ge 3L/2$ and the projection errors above vanish at polynomial rates. Both weights are bounded by $\theta$ on the restricted sample. Their fourth moments under the original law are bounded by $M_4/d^4$ with $(M_4,d)=(15,w_*)$ or $(100,pw_*)$, by spherical moments (for rank one use the centered fourth moment). Here $n\le\theta^2 qd^2/\sqrt{M_4}$ eventually on the stated maximum events.

For any unit $z$, put $X=qz^\top Pz$ and let $h'$ be the bounded weight. For $l\ge2$,
\[
 \mathbb E|h'X|^l/l!\le
 2\theta^{l-2}\sqrt{M_4}\,4^l/d^2
\]
under restriction by Cauchy--Schwarz and the uniform bound $\mathbb E X^{2l}\le(4l-1)!!$. Summing at $\pm1/(8\theta)$ bounds the log moment generating function after centering by $\sqrt{M_4}/(\theta^2d^2)$. Chernoff at $q/3$ and a quarter-net of size $9^q$ give operator error at most $2/3$ with high probability.

The moment bounds used here follow by writing an isotropic Gaussian as radius times direction. In dimension $q$ the even coordinate moment of order $2l$ is $(2l-1)!!/[q(q+2)\cdots(q+2l-2)]$. In particular the fourth moment of $qv^\top Pv-1$ tends to $60$. For Gaussian scoring the fourth moment of the standardized spherical form is at most $15$ by the traceless Gaussian calculation above, dividing by the eighth radial moment and using the formula for $\sigma^2$.

The uniform mean for Gaussian weights before clipping has norm $O(\sqrt p/(p^2w_*))$ by the fourth moment. The rank-one mean before clipping is
\[
 -\frac{2(A+\alpha)}{q(q+2)}(vv^\top-I/q).
\]
Restriction and clipping change the means by polynomially small multiples of $1/q$ by Hölder and the tail estimates. Thus in the sum the only nonvanishing mean term cancels $\alpha vv^\top$ up to $o(1)$ since $\alpha=O(L)$ and $n=O(pL^2)$. This leaves $R\succeq(1/3-o(1))I$ with high probability. For the rank-one law define $a'_j=v^\top P_jv$, $a'=(a'_j)_{j=1}^n$ and $\bar a'=n^{-1}\sum_j a'_j$. Relative to a fit starting at $I$, the change in $R$ is exactly
\[
 \alpha\left(vv^\top-\bar a'I-\sum_j[(K')^{-1}(a'-\bar a'\mathbf1)]_jP_j\right).
\]
Indeed, pairing the parenthesis with $P_i$ gives $a'_i-\bar a'-[K'(K')^{-1}(a'-\bar a'\mathbf1)]_i=0$. Lifting by $Q$ makes it orthogonal to the selected atoms as well. Taking
\[
 T=s_*I-\gamma(D+QRQ^\top),\qquad
 \gamma=s_*-b\ \text{or}\ s_*
\]
in the respective cases proves the score match theorem. Choosing frames by ordered Gram--Schmidt and returning zero on exceptional inputs gives measurable choices.

\section{The projection misses the winner}
\begin{proposition}\label{prop:rank}
Along sequences eventually in $J_2$, for $T_0=\Pi_W(uu^\top)$,
\[
 p\,u^\top T_0u=2k/p+k/(p+k)+o_{\Pr}(1).
\]
There is a measurable choice of the preceding certificate valid with probability tending to one and satisfying $u^\top Tu=o_{\Pr}(L/p)$.
\end{proposition}
\begin{proof}
In direction $v$ the centered weighted sum in the proof has variance $O(n/(q^2L^2))=o(1)$ by Cauchy--Schwarz and eighth spherical moments. Hence $v^\top Rv=1+o_{\Pr}(1)$. Use $\|\Pi_Vu\|=o_{\Pr}(1)$ and $s_*=O_{\Pr}(L/p)$ for the assertion about $T$.

For $z_i=ps_i$ the projection equations give $p\,u^\top T_0u=z^\top K_0^{-1}z/p$ with $(K_0)_{ij}=(d_i^\top d_j)^2$. The preceding Gram estimate without restriction replaces $K_0$ by $(1-1/p)I+\mathbf1\mathbf1^\top/p$ at cost $O_{\Pr}(p^{-1/8}k/p)$. The replacement gives
\[
 \frac{k}{p-1}\left(\overline{z^2}-\frac{k}{p+k-1}\bar z^2\right).
\]
The moments have means $3p/(p+2)$ and one respectively for $z^2$ and $z$. Their errors are $O_{\Pr}(k^{-1/2})$ by bounded fourth moments. Substitution proves the formula.
\end{proof}
\begin{corollary}\label{cor:projection}
For fixed $\varepsilon>0$ along sequences eventually in $J_2$ with $k\ge(1+\varepsilon)pL$, the largest eigenvalue of $T_0$ exceeds $s_*$ with probability tending to one.
\end{corollary}
\begin{proof}
Test against $u$ and use $ps_*/(2L)\to1$ in probability since $\log k\sim L$. Thus the least norm match fails even when an orthogonal correction succeeds.
\end{proof}

\section{Scope and reproducibility}
The analysis is restricted to one independent objective on the exact span. It leaves the optimal constants, noisy spans and adaptive deflation unresolved. The finite calculation illustrates a signed expansion and supplies no estimate of the asymptotic probabilities. The companion contains the exact computation and Lean proofs for all 15 of 15 compared statements.

\section{Data availability and use of AI}
Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Over\penalty5000{}ICARecovery\penalty5000{}Threshold} ($520$ declarations axiom-checked in the sealed snapshot; $505$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $15$ of $15$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 15/15 exact (automated check only). Witness module (Sanity.lean via OverICARecoveryThreshold/receipt.json): 12 of 12 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($43$ definitions, $15$ theorem signatures), $12$ of $12$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1901-08334-overcomplete-independent-compon-synthesis}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}24-\allowbreak{}000126}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:recover}: Uniform unique recovery & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}part1\_\allowbreak{}unique\_\allowbreak{}recovery} \\
Theorem~\ref{thm:fail}: Positive definite competitors & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}part2\_\allowbreak{}failure} \\
Corollary~\ref{cor:quadratic}: Failure at quadratic size & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}corollary1\_\allowbreak{}quadratic\_\allowbreak{}regime} \\
Corollary~\ref{cor:order}: Threshold orders and the earlier bound & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}corollary2\_\allowbreak{}threshold\_\allowbreak{}orders} \\
Corollary~\ref{cor:separate}: Different outcomes at the same size & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}corollary3\_\allowbreak{}separation} \\
Lemma~\ref{lem:program}: Optimal value and recovery & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}program13\_\allowbreak{}setting} \\
Lemma~\ref{lem:ind}: Independence of random atoms & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}atoms\_\allowbreak{}linear\penalty1000{}Independent\_\allowbreak{}ae} \\
Proposition~\ref{prop:simplex}: The simplex regime & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}finite\_\allowbreak{}simplex\_\allowbreak{}case} \\
Proposition~\ref{prop:edge}: Failure with one extra direction & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}boundary\_\allowbreak{}k\_\allowbreak{}eq\_\allowbreak{}p\_\allowbreak{}add\_\allowbreak{}one} \\
Proposition~\ref{prop:example}: Six atoms in five dimensions & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}example\_\allowbreak{}p5\_\allowbreak{}k6} \\
Lemma~\ref{lem:min}: The minimum norm match & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}min\penalty1000{}Norm\_\allowbreak{}score\penalty1000{}Match} \\
Theorem~\ref{thm:dual}: A strict dual certificate & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}dual\_\allowbreak{}certificate\_\allowbreak{}exists} \\
Proposition~\ref{prop:gap}: Gaussian maximum above the trace mean & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}dual\_\allowbreak{}gaussian\_\allowbreak{}gap\_\allowbreak{}ratio} \\
Proposition~\ref{prop:rank}: Rank-one projection and correction & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}dual\_\allowbreak{}rank\penalty1000{}One\_\allowbreak{}estimates} \\*
Corollary~\ref{cor:projection}: Failure of the projected objective & Lean Kernel & \texttt{Over\penalty1000{}ICARecovery\penalty1000{}Threshold.\allowbreak{}dual\_\allowbreak{}rank\penalty1000{}One\_\allowbreak{}projection\_\allowbreak{}fails} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}